\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Positive first L2-Betti number and convergence actions},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Cfam}{\mathcal{C}}
\newcommand{\Fpot}{\mathcal{F}_{\mathrm{pot}}}
\newcommand{\Ifam}{\mathcal{I}}
\newcommand{\FP}{\mathrm{FP}_2}
\newcommand{\bet}{\beta_1^{(2)}}
\newcommand{\distE}{d_E}
\newcommand{\cut}{\delta}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\title[Positive first $L^2$-Betti number and convergence actions]{Positive first $L^2$-Betti number and convergence actions}
\author{Fereydoun Memarzanjany}
\date{January 1, 2027}
\begin{document}

\begin{abstract}
Let $G$ be a discrete group of type $\mathrm{FP}_2$ over a nonzero commutative ring with identity. If its ordinary first $L^2$-Betti number is positive, we construct a minimal nonelementary discrete convergence action of $G$ on an infinite compact metrizable space. The space is connected when $G$ has one end. It follows that $G$ is acylindrically hyperbolic. For finitely presented groups this answers a question of Osin without assuming that any finite-index subgroup maps onto the integers. The homological hypothesis supplies a uniform step bound $L$ connecting the edges of every bond in a Cayley graph. We prove a two-potential inequality at radius $\lfloor L/2\rfloor$, optimal under its general cut hypotheses. Applying it to translates of an energy minimizer pinned on one edge gives the convergence action, with no restriction on torsion.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Positive first $L^2$-Betti number gives a finitely generated group a supply of nonconstant harmonic functions with finite energy. Can one recover a dynamical feature of negative curvature from this analytic information? We use a condition on cuts in a Cayley graph to build a compact boundary. When group elements escape to infinity, a subsequence sends every compact subset of the boundary outside one exceptional point uniformly towards a single point. The exceptional point can coincide with the attracting point.

Osin asked whether every finitely presented group with positive first $\ell^2$-Betti number is acylindrically hyperbolic \cite[v2, Problem~3.3, p.~6]{Osin2015}. His revised Theorem~1.1 proves this when the group maps onto $\Z$. A free product of two infinite finitely presented simple groups has positive first $L^2$-Betti number and no proper finite-index subgroup or epimorphism onto $\Z$ \cite[v2, p.~6]{Osin2015}. Indeed, each factor maps trivially to any finite group, and a finite-index subgroup gives a permutation action on its cosets. Even for residually finite groups the distinction matters. L\"uck approximation gives a map onto $\Z$ from a finite-index subgroup under the finiteness and positivity assumptions above. Osin's revised Corollary~1.2 concludes virtual acylindrical hyperbolicity. See \cite[v2, Theorem~2.1 and pp.~2, 5]{Osin2015} and the correction \cite[expanded version, Question~2 and \S1.5]{MinasyanOsin2019} concerning passage to finite extensions.

We answer the question by building an action of the entire group and applying Sun's criterion \cite[Corollary~1.3]{Sun2019}. The argument also applies under a homological finiteness condition over a single coefficient ring. Only the cut structure of the graph passes from that ring to the real analysis.

\begin{definition}[Homological finiteness, convergence actions, and acylindrical hyperbolicity]\label{def:conv-fp2}
Let $G$ be a discrete group.
\begin{enumerate}
  \item Let $R$ be a nonzero commutative ring with identity ($1_R \neq 0_R$), and view $R$ as the trivial left $RG$-module via $g \cdot r = r$ for $g \in G$ and $r \in R$. We say that $G$ is \emph{of type $\FP$ over $R$}, written $G \in \FP(R)$, if there exists an exact sequence of left $RG$-modules
  \[
    P_2 \xrightarrow{\;d_2\;} P_1 \xrightarrow{\;d_1\;} P_0 \xrightarrow{\;\varepsilon_0\;} R \longrightarrow 0
  \]
  in which $P_0,P_1,P_2$ are finitely generated projective left $RG$-modules. Exactness is required at $P_1,P_0,R$. One may extend this sequence to a resolution by taking free modules mapping onto successive kernels. Compare \cite[Chapter~VIII, \S4]{Brown1982}.
  \item Suppose $G$ is infinite and acts by homeomorphisms on an infinite compact metrizable space $M$. Following Sun \cite[\S4, pp.~1725--1726]{Sun2019}, the action is a \emph{discrete convergence action} (and $G$ acts as a \emph{discrete convergence group} on $M$) if every infinite sequence $(g_n)_{n \ge 1}$ of pairwise distinct elements of $G$ admits a subsequence $(g_{n_k})$ and points $a,b \in M$ (possibly equal) such that $g_{n_k}|_{M \setminus \{b\}}$ converges to the constant $a$ uniformly on compact subsets of $M \setminus \{b\}$. Equivalently, for every compact set $K \subseteq M \setminus \{b\}$ and every open neighborhood $U$ of $a$ in $M$, one has $g_{n_k}(K) \subseteq U$ for all sufficiently large $k$. The convergence action is \emph{nonelementary} if $G$ preserves setwise no nonempty subset of $M$ of cardinality at most two, and \emph{minimal} if every $G$-orbit in $M$ is dense in $M$.
  \item An isometric action of $G$ on a Gromov hyperbolic geodesic metric space $(S,d)$ is \emph{acylindrical} \cite[\S1]{Osin2016} if for every $\varepsilon > 0$ there exist $R_0, N_0 > 0$ such that for all $x,y \in S$ with $d(x,y) \ge R_0$, at most $N_0$ elements $g \in G$ satisfy $d(x,gx) \le \varepsilon$ and $d(y,gy) \le \varepsilon$. The group $G$ is \emph{acylindrically hyperbolic} if it admits an acylindrical isometric action on a Gromov hyperbolic geodesic metric space such that $G$ is not virtually cyclic and orbits are unbounded \cite[Theorems~1.1 and~1.2]{Osin2016}.
\end{enumerate}
\end{definition}

Throughout the paper, $\bet(G) = \dim_{\mathcal{N}(G)} H_1(G; \mathcal{N}(G)) \in [0,\infty]$ denotes the ordinary first $L^2$-Betti number of $G$ \cite[Definition~6.50 and Lemma~6.51]{Lueck2002}. The coefficient ring $R$ enters only through the homological finiteness hypothesis $G \in \FP(R)$.

\begin{theorem}\label{thm:main}
Let $G$ be a discrete group and let $R$ be a nonzero commutative ring with identity. Assume that $G$ is of type $\FP$ over $R$ and that $\bet(G) > 0$. Then the following hold.
\begin{enumerate}
  \item $G$ acts minimally by homeomorphisms as a nonelementary discrete convergence group on an infinite compact metrizable space $B$.
  \item If $G$ has one end, then $B$ is connected (and hence a nondegenerate metrizable continuum).
  \item $G$ is acylindrically hyperbolic.
\end{enumerate}
\end{theorem}

Every finitely presented group is of type $\FP(R)$ for each such $R$. Take the augmented cellular chains of the universal cover of a finite presentation complex. The chain groups through degree two are finite free over $\Z G$, and simple connectivity gives exactness in degrees zero and one. The relevant images are free abelian groups, so the short exact sequences onto these images split over $\Z$. Tensoring with $R$ over $\Z$ therefore preserves the required exactness even for nonflat $R$.

\begin{corollary}[Affirmative answer to Osin's Problem~3.3]\label{cor:osin33}
Every finitely presented group $G$ with $\bet(G)>0$ admits a minimal nonelementary discrete convergence action on an infinite compact metrizable space, connected when $G$ has one end, and is acylindrically hyperbolic. No virtual surjection onto $\Z$ is required.
\end{corollary}

The following consequences include the conclusions of \cite[v2, Corollaries~1.4 and~3.2]{Osin2015} under the new finiteness hypothesis. For countable groups write $G\in\mathcal C_{\rm reg}$ if $H_b^2(G,\ell^2(G))\ne0$. Use Thom's class $\mathcal D_{\rm reg}$ defined by positive group von Neumann dimension of the space of quasi-cocycles into the regular representation modulo bounded maps \cite[arXiv version, Definition~2.6 and preceding paragraph]{Thom2009}. In particular it includes nonamenable groups admitting an unbounded such quasi-cocycle by \cite[Lemma~2.3 and Corollary~2.5]{Thom2009}. A subgroup is strongly quasi-convex if quasi-geodesics between its points stay at bounded distance from it, with the bound depending only on the quasi-geodesic constants for a fixed word metric. For $\mathrm{PP}(2)$ we use the two-pair condition of \cite[Definition~1.1]{OsinToyosawaYang2026}. A mixed identity is a word with group coefficients that evaluates to the identity for all substitutions from the group \cite[v2, p.~3]{Osin2015}.

\begin{corollary}\label{cor:consequences}
Let $G$ be a discrete group of type $\FP$ over a nonzero commutative ring $R$ with identity.
\begin{enumerate}
  \item If $\bet(G) > 0$, then $G$ is SQ-universal (every countable group embeds in a quotient of $G$), has uncountably many normal subgroups, contains a strongly quasi-convex free subgroup of rank two, and satisfies property $\mathrm{PP}(2)$. In particular, every infinite simple group of type $\FP(R)$ satisfies $\bet(G) = 0$.
  \item If $\bet(G) > 0$, then $\dim H_b^2(G, \ell^p(G)) = \infty$ for all $1 \le p < \infty$. Consequently, every group in Thom's class $\mathcal{D}_{\mathrm{reg}}$ of type $\FP(R)$ lies in the Monod--Shalom class $\mathcal{C}_{\mathrm{reg}}$.
  \item If $\bet(G) > 0$ and $G$ has no nontrivial finite normal subgroups, then the reduced group $C^*$-algebra $C_r^*(G)$ is simple with unique trace, and $G$ satisfies no nontrivial mixed identity.
\end{enumerate}
\end{corollary}

\subsection*{Limits of finite generation}
Finite generation by itself does not suffice. For every prime $p$ and $m\ge2$, L\"uck and Osin \cite[Theorem~4.1]{LueckOsin2011} give infinite residually finite torsion $p$-groups on $m$ generators with $\bet$ arbitrarily close to $m-1$. Osin and Thom \cite[arXiv version, Theorem~1.1]{OsinThom2013} give infinite simple groups on $m$ generators with the same numerical property. The former cannot contain a nonabelian free group. An infinite simple group cannot be SQ-universal, since its only nontrivial quotient is itself and a countable group has only countably many finitely generated subgroups \cite[discussion after Theorem~2.33]{DahmaniGuirardelOsin2017}. When $\bet>0$ these examples must therefore fail the bond condition \eqref{eq:bond} for every finite symmetric generating set by Theorem~\ref{thm:graph-main}, Proposition~\ref{prop:ping-pong} and \cite[Theorem~8.1]{Osin2016}.

Osin, Toyosawa and Yang \cite[v2, Theorems~1.4, 1.6 and Corollary~4.6]{OsinToyosawaYang2026} obtain proper proximality for finitely generated groups with $\bet>0$. They obtain $\mathrm{PP}(3)$ for both families above with $m=3$ and $\bet>3/2$. Their Theorem~1.4(b) rules out $\mathrm{PP}(2)$ in the torsion case. We draw no such conclusion from simplicity. Remark~\ref{rem:rational-and-bb} gives examples illustrating how the coefficient ring matters.

\subsection*{Antecedents, attribution, and structure of the proof}
The central construction comes from OpenAI's preprint on the Singer conjecture \cite[\S\S2.3--4, especially Lemmas~2.7, 3.1--3.2, 3.5, 4.1--4.2 and Propositions~4.3, 4.5]{OpenAI2026}. It constructs a boundary from translates of a finite-energy minimizer and uses decay of edge pairings to obtain convergence. In that paper the action is an intermediate step in a contradiction argument for a Poincar\'e complex. The preprint coordinated by Alderliefste \cite[v1, Remark~5.3, p.~12]{Alderliefste2026} observes that statements 3.1--4.5 there require only positive first $L^2$-Betti number, finite presentation, one end and torsion-freeness. It announces a separate note on this case. Versions 2 and 3 omit the remark and retain the dependency table \cite[v3, Table~1, pp.~8--9]{Alderliefste2026}. In this restricted setting the minimal action on a nondegenerate continuum already gives the conclusion by Sun's theorem. The announced note was not located in the searches for this manuscript. We make no priority claim. No higher-dimensional vanishing argument from either preprint is needed here.

Here is where the proof changes. In Section~\ref{sec:bonds} we keep opposite directed edges separate, even at involutions, and count signed crossings in $R$ to bound the steps connecting a bond. Section~\ref{sec:potentials} uses Gaboriau's theorem to select adjacent pins for the energy minimizer. Every regular cut then contains one fixed edge. Integrating over two thresholds bounds a product of potential differences uniformly in the moving vertex, without auxiliary box coordinates. Sections~\ref{sec:compactification} and~\ref{sec:orbits} deduce convergence and exclude finite orbits on the boundary. Retaining the isolated vertices in the compactification makes the last argument work even for a hypothetical two-point boundary. One end enters only in the proof of connectedness.

\section{Methodology}\label{sec:methods}

This primarily AI-generated manuscript presents the convergence argument and its cut estimate together.

OpenAI GPT-6.3 Astra was used for the initial comparison of the Singer preprint with Sun's criterion. OpenAI Codex runs using GPT-6.3 Astra (Ultra and Max settings) developed the coefficient argument, edge pinning, the finite-orbit argument, the two-threshold refinement and its extremal graphs, and wrote finite graph checks. Google Gemini~4 Carbon (high setting) combined the drafts, added the shorter-arc step bound, the comparison of edge multiplicities, the Bestvina--Brady examples and the structural corollary, and prepared the first consolidated text and references. These tools also assisted with literature searches.

OpenAI Codex using GPT-6.3 Astra (Max setting) reviewed that earlier consolidated version and prepared this revision. Its work included checking the main argument against the sources, correcting the scope of Corollary~\ref{cor:osin33} and the sharpness claim, supplying the details of Remark~\ref{rem:rational-and-bb} and the endpoint argument for $p=1$, revising the references and reconstructing finite tests with Python~3.12.3. The proofs use no computational evidence or formal proof assistant. Section~\ref{sec:checks} gives all inputs and enumeration rules for independent verification of the illustrative tests. The scripts and logs are held privately.

\section{Homological finiteness and bounded-step connectivity of bonds}\label{sec:bonds}

Let $G$ be a finitely generated group and let $S \subseteq G \setminus \{1\}$ be a finite symmetric generating set ($S = S^{-1}$). Denote by $\Gamma = (G,E)$ the associated \emph{simple undirected Cayley graph}. Its vertex set is $G$, and its edge set $E$ consists of all unordered pairs $\{v,vs\}$ for $v \in G$ and $s \in S$. Because $1 \notin S$ and $E$ is a set of unordered pairs, $\Gamma$ is a connected $d$-regular simple graph ($d = |S|$ when $S \neq \emptyset$) without loops or parallel edges, even when $S$ contains elements of order two. Left multiplication by any $g \in G$ acts as a graph automorphism of $\Gamma$ via $v \mapsto gv$ and $\{u,w\} \mapsto \{gu,gw\}$. For any vertex subset $W \subseteq G$, write $\Gamma[W]$ for the induced subgraph on $W$.

\begin{definition}[Line-graph distance, cuts, and bonds]\label{def:bond}
Let $\Gamma = (V,E)$ be a connected simple graph.
\begin{enumerate}
  \item The \emph{line-graph distance} $\distE \colon E \times E \to \Z_{\ge 0}$ is the shortest-path metric on the line graph of $\Gamma$. Thus $\distE(e,e') = 0$ if $e = e'$, $\distE(e,e') = 1$ if $e \neq e'$ and $e \cap e' \neq \emptyset$, and in general $\distE(e,e')$ is the smallest $m \ge 0$ for which there exist edges $e = e_0, e_1, \dots, e_m = e'$ in $E$ with $e_{i-1} \cap e_i \neq \emptyset$ for all $1 \le i \le m$.
  \item For $U \subseteq V$, the \emph{cut} determined by $U$ is $\cut U = \{e \in E : |e \cap U| = 1\}$. A \emph{bond} of $\Gamma$ is a cut $\cut U$ for which both $U$ and $V \setminus U$ are nonempty and both induced subgraphs $\Gamma[U]$ and $\Gamma[V \setminus U]$ are connected. (In an infinite graph, a bond may be infinite.)
  \item Fix an integer $L \ge 1$. An edge subset $D \subseteq E$ is \emph{$L$-connected} if for every pair $e,e' \in D$ there exists a finite chain $e = c_0, c_1, \dots, c_r = e'$ in $D$ satisfying $\distE(c_{j-1}, c_j) \le L$ for all $1 \le j \le r$.
\end{enumerate}
\end{definition}

The additional graph hypothesis used with $\bet(G)>0$ is the existence of a finite symmetric generating set $S \subseteq G \setminus \{1\}$ and an integer $L \ge 1$ such that the simple Cayley graph $\Gamma = (G,E)$ satisfies the uniform cutset condition
\begin{equation}\label{eq:bond}
  \text{every bond of $\Gamma$ is $L$-connected.}
\end{equation}
For related mod-two cycle and cut arguments see Babson and Benjamini \cite{BabsonBenjamini1999} and Tim\'ar \cite[Theorem~5.1]{Timar2007}, \cite[Lemma~1]{Timar2013}. We prove the following theorem in Sections~\ref{sec:potentials}--\ref{sec:orbits}.

\begin{theorem}\label{thm:graph-main}
Let $G$ be a finitely generated group with $\bet(G) > 0$. If the simple Cayley graph $\Gamma$ of $G$ with respect to some finite symmetric generating set $S \subseteq G \setminus \{1\}$ satisfies \eqref{eq:bond} for an integer $L \ge 1$, then $G$ acts minimally by homeomorphisms as a nonelementary discrete convergence group on an infinite compact metrizable space $B$ (which is connected when $G$ has one end), and $G$ is acylindrically hyperbolic.
\end{theorem}

We now prove that $G \in \FP(R)$ over \emph{any} nonzero commutative ring $R$ with identity implies finite generation of $G$ together with \eqref{eq:bond} on the simple Cayley graph of \emph{each finite symmetric generating set} of $G$. To define $1$-chains on a simple graph $\Gamma = (V,E)$ over $R$, choose once and for all an arbitrary reference orientation $e = (e^-, e^+)$ of each undirected edge $e = \{e^-, e^+\} \in E$, let $C_0(\Gamma;R) = \bigoplus_{v \in V} R\,v$ and $C_1(\Gamma;R) = \bigoplus_{e \in E} R\,e$ be the free $R$-modules of finitely supported chains, define $\partial \colon C_1(\Gamma;R) \to C_0(\Gamma;R)$ by $\partial(e) = e^+ - e^-$, and set $Z_1(\Gamma;R) = \ker \partial$. A \emph{simple circuit} $C$ of length $m \ge 3$ in $\Gamma$ is a closed walk $(v_0, v_1, \dots, v_m = v_0)$ in $\Gamma$ whose vertices $v_0, \dots, v_{m-1}$ are pairwise distinct. Its associated $1$-cycle $c_C \in Z_1(\Gamma;R)$ assigns $+1_R$ to each edge $\{v_{i-1}, v_i\}$ traversed in its reference direction $(v_{i-1}, v_i) = (e^-, e^+)$ and $-1_R$ when traversed in the opposite direction.

\begin{lemma}\label{lem:fp2-bonds}
Let $G$ be a discrete group of type $\FP$ over a nonzero commutative ring $R$ with identity. Then $G$ is finitely generated. Moreover, for every finite symmetric generating set $S \subseteq G \setminus \{1\}$ of $G$, there exists an integer $\ell \ge 0$ such that every finitely supported cycle in $Z_1(\Gamma;R)$ on the simple Cayley graph $\Gamma = (G,E)$ is a finite $R$-linear combination of cycles of simple circuits in $\Gamma$ of length at most $\ell$, and consequently $\Gamma$ satisfies \eqref{eq:bond} with $L = \max(1, \lfloor \ell/2 \rfloor)$.
\end{lemma}

\begin{proof}
Let $P_2 \xrightarrow{d_2} P_1 \xrightarrow{d_1} P_0 \xrightarrow{\varepsilon_0} R \to 0$ be an exact sequence of left $RG$-modules with $P_0, P_1, P_2$ finitely generated projective, let $\varepsilon \colon RG \to R$ ($\sum_{g \in G} r_g g \mapsto \sum_{g \in G} r_g$) be the augmentation map with kernel $I = \ker \varepsilon$, and set $J = \ker \varepsilon_0 = \im d_1$ and $K_1 = \ker d_1 = \im d_2$. Note that $J$ and $K_1$ are finitely generated left $RG$-modules because $P_1$ and $P_2$ are finitely generated.

\emph{Step~1. Finite generation of $G$.} Applying Schanuel's lemma \cite[Chapter~VIII, 4.2]{Brown1982} to the two projective surjections $\varepsilon \colon RG \to R$ and $\varepsilon_0 \colon P_0 \to R$---concretely, splitting the pullback $\{(x,y) \in RG \oplus P_0 : \varepsilon(x) = \varepsilon_0(y)\}$ over its two projections onto $RG$ and $P_0$---yields an isomorphism of left $RG$-modules
\[
  I \oplus P_0 \;\cong\; J \oplus RG.
\]
Since $J$ and $RG$ are finitely generated over $RG$, so is $I \oplus P_0$, and hence its quotient $I$ is finitely generated as a left $RG$-module. Because every $\sum_{g \in G} r_g g \in I$ equals $\sum_{g \in G \setminus \{1\}} r_g (g - 1)$, the elements $\{g - 1 : g \in G \setminus \{1\}\}$ generate $I$ over $R$ and a fortiori over $RG$. Expressing each of a finite set of $RG$-module generators of $I$ as a finite $RG$-linear combination of elements $s - 1$ gives a finite symmetric subset $S_0 \subseteq G \setminus \{1\}$ such that $\{s - 1 : s \in S_0\}$ generates $I$ as a left $RG$-module. Let $U = \langle S_0 \rangle \le G$, and consider the free $R$-module $R[G/U]$ on the left cosets $\{gU : g \in G\}$ with left $G$-action $h \cdot (gU) = (hg)U$. The $RG$-linear surjection $\pi_U \colon RG \to R[G/U]$, $g \mapsto gU$, satisfies $\pi_U(g(s - 1)) = (gs)U - gU = 0$ for all $g \in G$ and $s \in S_0$, so $\pi_U$ vanishes on $I$. For every $g \in G$ we have $g - 1 \in I$, whence $gU - 1U = \pi_U(g - 1) = 0$ in the free $R$-module $R[G/U]$. Since $1_R \neq 0_R$, the basis elements $gU$ and $1U$ cannot be distinct. Thus $g \in U$ for all $g \in G$, proving $G = \langle S_0 \rangle$.

\emph{Step~2. Directed Cayley edges and involutions.} Now let $S \subseteq G \setminus \{1\}$ be \emph{any} finite symmetric generating set of $G$. If $G = \{1\}$, then $S = \emptyset$, $E = \emptyset$, $Z_1(\Gamma;R) = 0$, and $\Gamma$ has no bonds, so the claims hold vacuously with $\ell = 0$ and $L = 1$. Assume henceforth $G \neq \{1\}$, so $S \neq \emptyset$. By induction on word length via $gt - 1 = g(t - 1) + (g - 1)$ for $t \in S$, the finite set $\{s - 1 : s \in S\}$ generates $I$ as a left $RG$-module.

To preserve projectivity at generators of order two when $2_R$ is not a unit in $R$, form first the \emph{directed} Cayley graph $\vec{\Gamma} = (G, \vec{E})$ with directed edge set $\vec{E} = G \times S$, where $(v,s) \in \vec{E}$ has tail $v$ and head $vs$. Note that even when $s^2 = 1$, the two opposite directed edges $(v,s)$ and $(vs,s)$ between $v$ and $vs$ have distinct first coordinates $v \neq vs$ because $s \neq 1$. Left multiplication $g \cdot (v,s) = (gv,s)$ acts freely on $\vec{E}$ with finite quotient $S$, so $C_1(\vec{\Gamma};R) = \bigoplus_{e \in \vec{E}} R\,e$ is a finitely generated \emph{free} left $RG$-module with basis $\{(1,s) : s \in S\}$. Its $RG$-linear boundary map $\partial_1 \colon C_1(\vec{\Gamma};R) \to RG$, $\partial_1(v,s) = vs - v = v(s - 1)$, has image $\sum_{s \in S} RG(s - 1) = I$. Put $Z_1(\vec{\Gamma};R) = \ker \partial_1$. Using the isomorphism $\varphi \colon I \oplus P_0 \xrightarrow{\sim} J \oplus RG$ from Step~1, compare the two projective surjections
\[
  \varphi \circ (\partial_1 \oplus \mathrm{id}_{P_0}) \colon C_1(\vec{\Gamma};R) \oplus P_0 \twoheadrightarrow J \oplus RG,
  \qquad
  d_1 \oplus \mathrm{id}_{RG} \colon P_1 \oplus RG \twoheadrightarrow J \oplus RG,
\]
whose kernels are $Z_1(\vec{\Gamma};R)$ and $K_1$, respectively. A second application of Schanuel's lemma gives an isomorphism of left $RG$-modules
\begin{equation}\label{eq:schanuel-two}
  Z_1(\vec{\Gamma};R) \oplus P_1 \oplus RG \;\cong\; K_1 \oplus C_1(\vec{\Gamma};R) \oplus P_0.
\end{equation}
Since $K_1$, $C_1(\vec{\Gamma};R)$, and $P_0$ are finitely generated over $RG$, the direct summand $Z_1(\vec{\Gamma};R)$ is finitely generated as a left $RG$-module.

On the simple undirected Cayley graph $\Gamma = (G,E)$, make $C_1(\Gamma;R)$ into a left $RG$-module by setting $g \star e = \varepsilon(g,e)\,(ge)$ for $g \in G$ and $e = (e^-, e^+) \in E$, where $ge = \{ge^-, ge^+\} \in E$ and $\varepsilon(g,e) \in \{+1_R, -1_R\}$ equals $+1_R$ if $((ge)^-, (ge)^+) = (ge^-, ge^+)$ and $-1_R$ if $((ge)^-, (ge)^+) = (ge^+, ge^-)$. Then $\partial(g \star e) = ge^+ - ge^- = g\,\partial(e)$, and the map $\pi \colon C_1(\vec{\Gamma};R) \to C_1(\Gamma;R)$ sending $(v,s)$ to $+e$ when $e = \{v,vs\}$ has reference orientation $(v,vs)$ and to $-e$ when $e$ has reference orientation $(vs,v)$ is left $RG$-linear with $\partial \circ \pi = \partial_1$. Furthermore, $\pi$ maps $Z_1(\vec{\Gamma};R)$ \emph{surjectively} onto $Z_1(\Gamma;R)$. Indeed, for each $e = (e^-, e^+) \in E$, the element $s_e = (e^-)^{-1} e^+$ belongs to $S$ and satisfies $\pi(e^-, s_e) = +e$ and $\partial_1(e^-, s_e) = e^+ - e^- = \partial(e)$, so any cycle $z = \sum_{e \in E} r_e\,e \in Z_1(\Gamma;R)$ lifts to $\tilde{z} = \sum_{e \in E} r_e\,(e^-, s_e) \in \ker \partial_1 = Z_1(\vec{\Gamma};R)$ with $\pi(\tilde{z}) = z$. Hence $Z_1(\Gamma;R)$ is finitely generated as a left $RG$-module.

\emph{Step~3. Spanning-forest decomposition into bounded circuits.} Choose a finite set of $RG$-module generators $z_1, \dots, z_m$ of $Z_1(\Gamma;R)$. For each $z_j = \sum_{e \in E} r_{j,e}\,e$, let $E_j = \{e \in E : r_{j,e} \neq 0\}$ be its finite edge support, let $\Gamma_j$ be the finite subgraph of $\Gamma$ formed by $E_j$ and its endpoints, and fix a maximal spanning forest $T_j \subseteq E_j$ of $\Gamma_j$. For every non-forest edge $e = (e^-, e^+) \in E_j \setminus T_j$, the unique simple path in $T_j$ from $e^+$ to $e^-$ combines with $(e^-, e^+)$ to form a simple circuit $C_{j,e}$ in $\Gamma_j$ whose cycle $c_{C_{j,e}} \in Z_1(\Gamma;R)$ has coefficient $+1_R$ on $e$ and vanishes on all other edges of $E_j \setminus T_j$. The difference
\[
  z'_j \;=\; z_j - \sum_{e \in E_j \setminus T_j} r_{j,e}\, c_{C_{j,e}} \;\in\; Z_1(\Gamma;R)
\]
is supported inside the finite forest $T_j$. If $\supp(z'_j) \subseteq T_j$ were nonempty, $\supp(z'_j)$ would have a leaf vertex $v$ incident to a unique edge $e_0 \in \supp(z'_j)$, forcing the $v$-coefficient of $\partial(z'_j) = 0$ to be $\pm r'_{j,e_0} = 0$, a contradiction. Thus $z'_j = 0$, so each $z_j$ is an $R$-linear combination of simple circuits in $\Gamma_j$. Let $\ell \ge 0$ be the maximum edge-length among all simple circuits $C_{j,e}$ occurring across $j = 1, \dots, m$ (with $\ell = 0$ if every $E_j \setminus T_j$ is empty). Because left translation $g \star c_C = \pm c_{g(C)}$ preserves circuit lengths, every cycle in $Z_1(\Gamma;R)$ is a finite $R$-linear combination of cycles $c_C$ of simple circuits $C$ in $\Gamma$ of length at most $\ell$.

\emph{Step~4. Signed crossings and $L$-connectivity of bonds.} Put $L = \max(1, \lfloor \ell/2 \rfloor)$. Note that any two edges on a common simple circuit $C$ of length $q \le \ell$ can be joined along the shorter of the two arcs of $C$ in at most $\lfloor q/2 \rfloor \le \lfloor \ell/2 \rfloor \le L$ line-graph steps, so their $\distE$-distance is at most $L$.

Let $D = \cut U$ be any bond of $\Gamma$ (possibly infinite), so $U$ and $G \setminus U$ are nonempty and $\Gamma[U]$, $\Gamma[G \setminus U]$ are connected. Suppose toward a contradiction that $D$ is not $L$-connected. Partition $D = D_1 \sqcup D_2$ into two nonempty disjoint subsets such that $\distE(e_1, e_2) > L$ for all $e_1 \in D_1$ and $e_2 \in D_2$. In particular, no simple circuit of length at most $\ell$ can contain both an edge of $D_1$ and an edge of $D_2$. Define an $R$-linear functional $\Phi \colon C_1(\Gamma;R) \to R$ on finitely supported $1$-chains by setting, on each basis edge $e = (e^-, e^+) \in E$,
\[
  \Phi(e) \;=\;
  \begin{cases}
    +1_R & \text{if } e \in D_1,\ e^- \in U,\text{ and } e^+ \in G \setminus U,\\
    -1_R & \text{if } e \in D_1,\ e^- \in G \setminus U,\text{ and } e^+ \in U,\\
    0_R  & \text{if } e \notin D_1.
  \end{cases}
\]
Define also $\Psi \colon C_0(\Gamma;R) \to R$ by $\Psi(\sum_{v \in G} a_v\,v) = \sum_{v \in G \setminus U} a_v$ (a finite sum). Direct evaluation on basis edges shows that $\Phi(e) = \Psi(\partial e)$ for every edge $e \in E \setminus D_2$. Now let $C$ be any simple circuit of length at most $\ell$. If $C$ contains no edge of $D_1$, then $\Phi(c_C) = 0_R$ by definition. If $C$ contains an edge of $D_1$, then $C$ contains no edge of $D_2$, so $c_C$ is supported in $E \setminus D_2$ and hence $\Phi(c_C) = \Psi(\partial c_C) = \Psi(0) = 0_R$. By Step~3 and $R$-linearity, $\Phi$ vanishes identically on $Z_1(\Gamma;R)$.

On the other hand, pick an edge $e_1 \in D_1$ with endpoints $u_1 \in U$, $v_1 \in G \setminus U$ and an edge $e_2 \in D_2$ with endpoints $u_2 \in U$, $v_2 \in G \setminus U$. Since $\Gamma[G \setminus U]$ and $\Gamma[U]$ are connected, there exist a finite path $P_{\mathrm{out}}$ in $\Gamma[G \setminus U]$ from $v_1$ to $v_2$ and a finite path $P_{\mathrm{in}}$ in $\Gamma[U]$ from $u_2$ to $u_1$, neither of which uses any edge of $\cut U = D_1 \sqcup D_2$. Traversing $e_1$ from $u_1$ to $v_1$, then $P_{\mathrm{out}}$ from $v_1$ to $v_2$, then $e_2$ from $v_2$ to $u_2$, and finally $P_{\mathrm{in}}$ from $u_2$ to $u_1$ defines a closed $1$-chain $w_0 \in Z_1(\Gamma;R)$ whose only edge in $D_1$ is $e_1$ traversed from $U$ to $G \setminus U$. Therefore $0_R = \Phi(w_0) = 1_R$, contradicting $1_R \neq 0_R$. Thus every bond of $\Gamma$ is $L$-connected.
\end{proof}

\begin{remark}[Coefficients and examples]\label{rem:rational-and-bb}
\leavevmode
\begin{enumerate}
\item Over $\Q$ the directed graph can serve as the $1$-skeleton of a free cocompact $G$-complex with vanishing first rational homology. Lift each of the finitely many generating circuits of Step~3 to a directed edge path with the same successive vertices, and attach one free $G$-orbit of cells along its translates. \emph{Also} attach such an orbit along each two-edge walk $(1,s),(s,s^{-1})$ for $s\in S$. Use distinct cells indexed by $G$ even when translates trace the same loop. Indeed, for each simple edge the two directed basis vectors have opposite images under $\pi$. Their sum generates the kernel on that pair. Subtracting translates of the lifted circuits from any directed cycle therefore leaves a combination of these two-edge boundaries. This proves $H_1(Y;\Q)=0$ for the resulting complex $Y$, and hence $H^1(Y;\R)=0$ by extension of scalars and duality over a field. The augmented rational chains can be continued above degree two by taking free modules onto the successive kernels.

There is no coefficient change in the proof of Lemma~\ref{lem:fp2-bonds}. For example, a cell attached twice around a triangle spans its cycle space over $\Q$ or $\F_3$ but has zero boundary over $\F_2$. This illustrates only the loss of spanning on reduction modulo two. No passage from positive characteristic to $\R$ is needed.

\item Let $L$ be the barycentric subdivision of a finite simplicial triangulation of $\R P^2$. It is flag since pairwise comparable faces form a chain. Let $H$ be the kernel of the map onto $\Z$ taking every standard generator of the right-angled Artin group on $L$ to $1$. Here the generators are the vertices, with commutation relations along edges. For distinct generators $a,b$, the element $ab^{-1}\in H$ has infinite order by abelianization. We have $\pi_1(L)=\Z/2\Z$, and $H_1(L;R)\cong R/2R$ by universal coefficients. The Bestvina--Brady Main Theorem \cite[pp.~446--447, 460]{BestvinaBrady1997} gives that $H$ is finitely generated, is not finitely presented, and is of type $\FP(R)$ exactly when $2$ is a unit in $R$.

Consider either of the groups
\[
 G_1=H*\Z,\qquad G_2=H*_{\Z}\pi_1(\Sigma_g), \quad g\ge2,
\]
where $\Sigma_g$ is a closed orientable surface and the amalgamation uses any injections. Such injections exist since both factors have elements of infinite order, as seen in their ambient or own abelianizations. Both groups likewise have type $\FP(R)$ exactly when $2$ is a unit. In particular neither is finitely presented, and both work over $\Q$ and over fields of odd characteristic.

To prove the equivalence, write $G=H*_{C}J$, with $C$ trivial for $G_1$ and infinite cyclic for $G_2$. The augmented chains of the Bass--Serre tree \cite[Chapter~I, \S4]{Serre1980} give
\[
 0\longrightarrow R[G/C]\longrightarrow
 R[G/H]\oplus R[G/J]\longrightarrow R\longrightarrow 0.
\]
For each subgroup $U$ appearing here, inducing a projective resolution of $R$ over $RU$ gives one of $R[G/U]$ over $RG$, since $RG$ is free as a right $RU$-module. The trivial group, the infinite cyclic group and the surface group are finitely presented. The left term and the $J$-summand thus have projective resolutions finitely generated through degree two. If $H$ has type $\FP(R)$, the mapping cone of a chain lift of the injection resolves $R$ with the same finiteness. Indeed its positive homology vanishes by the exact homology sequence and injectivity in degree zero. Conversely, if $G$ has type $\FP(R)$, the horseshoe construction gives the same finiteness for the middle term. To see this, lift the degree-zero projectives of the quotient to the middle module, add the projectives for the submodule, and repeat on the short exact sequences of kernels.

Now take finite symmetric generating sets for $H,J$ and induce their directed edge presentations of the trivial modules. In their direct sum the kernel at degree one is finitely generated by the two pullback comparisons used in Lemma~\ref{lem:fp2-bonds}, applied to the middle module. Hence so is its summand $RG\otimes_{RH}Z_1(\vec\Gamma_H;R)$. To descend finite generation, collect the finitely many second factors in a generating family of tensors. The quotient of $Z_1(\vec\Gamma_H;R)$ by their $RH$-span induces to zero and is itself zero since $RG$ is a nonzero free right $RH$-module. Mapping a finite free module onto this kernel proves $H\in\FP(R)$.

For completeness the ordinary first $L^2$-Betti numbers are
\[
 \bet(G_1)=\bet(H)+1,\qquad
 \bet(G_2)=\bet(H)+2g-2.
\]
Apply $\operatorname{Tor}^{\mathbb C G}_*(\mathcal N(G),-)$ to the tree sequence over $\mathbb C$. Extending an integral free resolution to $\mathbb C$ preserves exactness by flatness. The induced resolutions above and induction for von Neumann dimension \cite[Definition~6.50, Lemma~6.51 and Theorem~6.54(7)--(8)]{Lueck2002} give dimension $\beta_i^{(2)}(U)$ for the term in degree $i$ from $\mathbb C[G/U]$. All vertex groups are infinite, so their degree-zero dimensions vanish. The edge group has first Betti number zero and degree-zero dimension $1$ or $0$, respectively. Additivity of dimension in the long exact sequence \cite[Theorem~6.7(4b)]{Lueck2002} now gives the formulas, since the circle and the aspherical surface have first $L^2$-Betti numbers $0$ and $2g-2$ by the Euler characteristic formula and, for the surface, duality \cite[Theorem~1.35(2)--(3)]{Lueck2002}.

If $H$ has one end, so does $G_2$. Use the union of finite generating sets of the factors. For the surface group take the standard polygon presentation. The universal cover tiles the plane by compact polygons, with its Cayley graph as $1$-skeleton. The finitely many tiles incident to any deleted vertices fit in a disk. Vertices outside this disk can be joined through tiles meeting the exterior, along their boundaries and avoiding the deleted vertices. Thus each left coset of either factor carries a copy of a one-ended Cayley graph. After deleting finitely many vertices, the unique infinite components in neighboring cosets meet, since their intersection originally contains an infinite coset of $C$ and only finitely many vertices of either coset lie outside its surviving infinite component. The latter finiteness follows from local finiteness and one-endedness. The tree is connected and only finitely many cosets meet the deleted set, so these components form a connected cofinite subgraph.
\end{enumerate}
\end{remark}

\section{Pairs of cuts, pinned Dirichlet minimizers, and the cut radius}\label{sec:potentials}

We first prove a purely graph-theoretic inequality bounding the product of variations of two real-valued potentials on any countable connected simple graph in terms of edge gradients within line-graph distance $k = \lfloor L/2 \rfloor$, and verify that the radius $\lfloor L/2 \rfloor$ is optimal for the stated cut hypotheses. We then construct a single-edge-pinned Dirichlet energy minimizer on the simple Cayley graph $\Gamma = (G,E)$ and deduce the uniform translated decay estimate.

\subsection*{A sharp interaction radius for pairs of cuts}

\begin{lemma}[Cut-pair radius bound]\label{lem:cut-pair}
Let $\Gamma = (V,E)$ be a connected simple graph, let $L \ge 1$ be an integer, and set $k = \lfloor L/2 \rfloor$. Let $U, T \subseteq V$ satisfy the following conditions.
\begin{enumerate}
  \item $\Gamma[U]$ is connected and $U$ meets both $T$ and $V \setminus T$.
  \item The cut $\cut T$ is $L$-connected.
  \item At least one edge of $\cut T$ has an endpoint in $V \setminus U$.
\end{enumerate}
Then $\cut U$ and $\cut T$ are nonempty and
\[
  \min_{a \in \cut U,\; b \in \cut T} \distE(a,b) \;\le\; \lfloor L/2 \rfloor.
\]
\end{lemma}

\begin{proof}
Pick $u_1 \in U \cap T$ and $u_2 \in U \setminus T$. Since $\Gamma[U]$ is connected, a path in $\Gamma[U]$ from $u_1$ to $u_2$ must traverse an edge $b_{\mathrm{in}} \in \cut T$ both of whose endpoints belong to $U$. By assumption~(3), there also exists an edge $b_{\mathrm{out}} \in \cut T$ having at least one endpoint in $V \setminus U$. In particular $U$ and $V \setminus U$ are both nonempty, so $\cut U$ is nonempty by connectedness of $\Gamma$.

If $\cut U \cap \cut T \neq \emptyset$, choosing $a = b \in \cut U \cap \cut T$ gives $\distE(a,b) = 0 \le k$. Assume now that $\cut U \cap \cut T = \emptyset$. Then no edge $b \in \cut T$ has exactly one endpoint in $U$, so every $b \in \cut T$ satisfies either $b \subseteq U$ or $b \subseteq V \setminus U$. In particular $b_{\mathrm{in}} \subseteq U$ and $b_{\mathrm{out}} \subseteq V \setminus U$. Because $\cut T$ is $L$-connected, there exists a finite chain $b_{\mathrm{in}} = c_0, c_1, \dots, c_r = b_{\mathrm{out}}$ in $\cut T$ with $\distE(c_{j-1}, c_j) \le L$ for all $1 \le j \le r$. Choose an index $j \in \{1,\dots,r\}$ for which $c_{j-1} \subseteq U$ and $c_j \subseteq V \setminus U$, put $m = \distE(c_{j-1}, c_j) \le L$, and let $c_{j-1} = e_0, e_1, \dots, e_m = c_j$ be a shortest path in the line graph of $\Gamma$.

We claim that $e_i \in \cut U$ for some $i \in \{1,\dots,m-1\}$. Otherwise every $e_i$ ($0 \le i \le m$) would satisfy either $e_i \subseteq U$ or $e_i \subseteq V \setminus U$. Since $e_0 \subseteq U$ and $e_{i-1} \cap e_i \neq \emptyset$ for each $1 \le i \le m$, induction on $i$ would force $e_i \subseteq U$ for all $i$, contradicting $e_m \subseteq V \setminus U$. Fixing an index $i$ with $e_i \in \cut U$ and noting that $e_0, e_m \in \cut T$, we obtain
\begin{align*}
  \min_{a \in \cut U,\; b \in \cut T} \distE(a,b)
  &\;\le\; \min\bigl(\distE(e_i, e_0),\, \distE(e_i, e_m)\bigr) \\
  &\;\le\; \min(i, m - i) \;\le\; \lfloor m/2 \rfloor \;\le\; \lfloor L/2 \rfloor. \qedhere
\end{align*}
\end{proof}

For any function $F \colon V \to \R$ and any edge $a = \{u,w\} \in E$, write $|dF(a)| = |F(u) - F(w)|$, which is independent of edge orientation, and write $s_+ = \max(s,0)$ for $s \in \R$.

\begin{proposition}[Two-potential integral inequality]\label{prop:two-potentials}
Let $\Gamma = (V,E)$ be a countable connected simple graph, let $L \ge 1$ be an integer, and put $k = \lfloor L/2 \rfloor$. Let $F, H \colon V \to \R$ and $x,v,y,z \in V$ be vertices with $\{y,z\} \in E$ such that the closed interval between $H(y)$ and $H(z)$ contains the closed interval between $H(x)$ and $H(v)$. Put $s = \min(F(x), F(v))$. Make the following two assumptions.
\begin{enumerate}
  \item For Lebesgue-almost every $u$ with $F(y) < u < s$, the superlevel set $\{w \in V : F(w) > u\}$ induces a connected subgraph of $\Gamma$.
  \item For Lebesgue-almost every $t$ between $H(x)$ and $H(v)$, the cut $\cut\{w \in V : H(w) > t\}$ is $L$-connected.
\end{enumerate}
Then
\begin{equation}\label{eq:general-product}
  (s - F(y))_+\, |H(v) - H(x)|
  \;\le\;
  \sum_{\substack{a,b \in E \\ \distE(a,b) \le \lfloor L/2 \rfloor}} |dF(a)|\, |dH(b)|,
\end{equation}
allowing $+\infty$ if the series on the right diverges.
\end{proposition}

\begin{proof}
If $s \le F(y)$ or $H(v) = H(x)$, the left-hand side of \eqref{eq:general-product} is zero while the right-hand side is nonnegative. Assume therefore that $F(y) < s$ and $H(v) \neq H(x)$, and consider the open intervals $I_F = (F(y), s)$ and $I_H = (\min(H(x), H(v)), \max(H(x), H(v)))$. Because $V$ is countable, $F(V)$ and $H(V)$ have Lebesgue measure zero. For Lebesgue-almost every $(u,t) \in I_F \times I_H$ avoiding $F(V)$ and $H(V)$, set $U_u = \{w \in V : F(w) > u\}$ and $T_t = \{w \in V : H(w) > t\}$. The hypotheses now give all four facts below.
\begin{itemize}
  \item $\Gamma[U_u]$ is connected, and $x,v \in U_u$ because $u < s = \min(F(x), F(v))$.
  \item One of $x,v$ belongs to $T_t$ and the other to $V \setminus T_t$ because $t \in I_H$, so $U_u$ meets both $T_t$ and $V \setminus T_t$.
  \item $\cut T_t$ is $L$-connected.
  \item Since $t \in I_H$ lies strictly between $H(y)$ and $H(z)$, the edge $\{y,z\}$ belongs to $\cut T_t$, while $F(y) < u$ gives $y \in V \setminus U_u$.
\end{itemize}
Lemma~\ref{lem:cut-pair} therefore applies to $(U_u, T_t)$ and yields
\[
  1 \;\le\; \sum_{\substack{a,b \in E \\ \distE(a,b) \le k}} \mathbf{1}_{\{a \in \cut U_u\}}\, \mathbf{1}_{\{b \in \cut T_t\}}.
\]
Integrating over $(u,t) \in I_F \times I_H$ and applying Tonelli's theorem over the countable index set $\{(a,b) \in E \times E : \distE(a,b) \le k\}$ gives
\begin{align*}
  (s - F(y))_+\, |H(v) - H(x)|
  &\;\le\; \sum_{\substack{a,b \in E \\ \distE(a,b) \le k}}
    \left(\int_{I_F} \mathbf{1}_{\{a \in \cut U_u\}}\, du\right)
    \left(\int_{I_H} \mathbf{1}_{\{b \in \cut T_t\}}\, dt\right) \\
  &\;\le\; \sum_{\substack{a,b \in E \\ \distE(a,b) \le k}} |dF(a)|\, |dH(b)|,
\end{align*}
because for each edge $a = \{w_1, w_2\} \in E$, the set of $u \in \R \setminus \{F(w_1), F(w_2)\}$ with $a \in \cut U_u$ is the open interval between $F(w_1)$ and $F(w_2)$, of length $|dF(a)|$, and similarly for $b$ and $H$.
\end{proof}

\begin{proposition}[Sharpness of $\lfloor L/2 \rfloor$ and necessity of both cut hypotheses]\label{prop:sharp-radius}
\leavevmode
\begin{enumerate}
  \item For every integer $L \ge 2$, let $C_{2L}$ be the cycle on $\Z/2L\Z$ with edges $e_i = \{i, i+1\}$ ($0 \le i \le 2L-1$). Then $L$ is the smallest integer for which every bond of $C_{2L}$ is $L$-connected, while for $k = \lfloor L/2 \rfloor$, setting
  \[
    U = \{0,\dots,L-1\}, \qquad T = \{0,\dots,k-1\} \cup \{L+k,\dots,2L-1\},
  \]
  $F = \mathbf{1}_U$, $H = \mathbf{1}_T$, $x = 0$, $v = k$, $y = L+k-1$, and $z = L+k$ satisfies all hypotheses of Proposition~\ref{prop:two-potentials} (with both sides of $\cut U$ and $\cut T$ connected) and gives left-hand side $1$ in \eqref{eq:general-product}, whereas $\min_{a \in \cut U, b \in \cut T} \distE(a,b) = k$, so replacing $\lfloor L/2 \rfloor$ by any smaller nonnegative integer makes the right-hand side of \eqref{eq:general-product} vanish. (For $L = 1$, $\lfloor L/2 \rfloor = 0$ is already the smallest nonnegative radius.)
  \item For every integer $r \ge 0$, setting $L = 2r + 2$ in~(1) yields minimum cut distance $\min_{a \in \cut U,\, b \in \cut T} \distE(a,b) = r + 1$, so no fixed radius $r$ suffices in \eqref{eq:general-product} if assumption~(2) of Proposition~\ref{prop:two-potentials} is omitted.
  \item For every integer $r \ge 0$, on the path $P_{2r+4}$ with vertices $\{0,1,\dots,2r+3\}$ and edges $\{i,i+1\}$ ($0 \le i \le 2r+2$), every bond is a singleton (hence $1$-connected), yet setting $F = \mathbf{1}_{\{0,2r+3\}}$, $H = \mathbf{1}_{\{0,\dots,r+1\}}$, $x = 0$, $v = 2r+3$, $y = r+1$, and $z = r+2$ violates only connectedness of $\{F > u\}$ and gives left-hand side $1$ while the cut edges $\{0,1\}, \{2r+2, 2r+3\}$ of $F$ lie at $\distE$-distance $r+1$ from the single cut edge $\{r+1, r+2\}$ of $H$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), every bond of $C_{2L}$ consists of two edges separating complementary nontrivial arcs. The maximum line-graph distance between two edges of $C_{2L}$ is $L$ (attained by antipodal edges $\{L-1,L\}$ and $\{2L-1,0\}$), so $L$ is the least uniform step connecting every bond. With $k = \lfloor L/2 \rfloor \ge 1$, both $U$ and $C_{2L} \setminus U = \{L,\dots,2L-1\}$ are paths of $L$ vertices, and both $T$ (a cyclic arc of $L$ vertices from $L+k$ through $0$ to $k-1$) and $C_{2L} \setminus T = \{k,\dots,L+k-1\}$ are paths of $L$ vertices, so both cuts are bonds. Moreover $x = 0 \in U \cap T$, $v = k \in U \setminus T$, $y = L+k-1 \notin U \cup T$, $z = L+k \in T \setminus U$, and $\{y,z\} = e_{L+k-1} \in E(C_{2L})$, giving $(s - F(y))_+ |H(v) - H(x)| = (1 - 0) \cdot |0 - 1| = 1$. The cuts are $\cut U = \{e_{L-1}, e_{2L-1}\}$ and $\cut T = \{e_{k-1}, e_{L+k-1}\}$. In the line graph $L(C_{2L}) \cong C_{2L}$, the four shortest cyclic distances between $\{L-1, 2L-1\}$ and $\{k-1, L+k-1\}$ modulo $2L$ take the values $L - k$ and $k$, whose minimum is $\min(k, L-k) = k = \lfloor L/2 \rfloor$. Thus every pair $(a,b)$ with $\distE(a,b) < k$ has $|dF(a)|\,|dH(b)| = 0$. Assertions~(2) and~(3) follow immediately by direct inspection of the listed cut edges.
\end{proof}

Note that Proposition~\ref{prop:sharp-radius}(1) establishes optimality of $\lfloor L/2 \rfloor$ for the cut-connectivity hypotheses of Proposition~\ref{prop:two-potentials}. Whether a smaller radius could hold specifically for edge-pinned energy minimizers on Cayley graphs is a separate question not needed below.

\subsection*{Dirichlet gradient spaces and the single-edge-pinned minimizer}

Return now to a finitely generated group $G$ and the simple Cayley graph $\Gamma = (G,E)$ of a finite symmetric generating set $S \subseteq G \setminus \{1\}$, with a fixed reference orientation $e = (e^-, e^+)$ on each $e \in E$ and difference operator $df(e) = f(e^+) - f(e^-)$ for $f \colon G \to \R$. Define the real Dirichlet gradient spaces
\begin{align*}
  \D &\;=\; \bigl\{df \in \ell^2(E;\R) : f \colon G \to \R\bigr\}, \\
  \D_0 &\;=\; \overline{\bigl\{df : f \colon G \to \R \text{ has finite support}\bigr\}},
\end{align*}
where the closure is taken in the Hilbert space $\ell^2(E;\R)$. For any finite closed walk $W = (v_0, v_1, \dots, v_m = v_0)$ in $\Gamma$, summing $\pm \omega(\{v_{i-1}, v_i\})$ with the walk orientation defines a continuous linear functional $\Lambda_W \colon \ell^2(E;\R) \to \R$. An element $\omega \in \ell^2(E;\R)$ belongs to $\D$ if and only if $\Lambda_W(\omega) = 0$ for every finite closed walk $W$ (integrating $\omega$ along paths from $1 \in G$ when all closed-walk sums vanish). Hence $\D = \bigcap_W \ker \Lambda_W$ is a closed linear subspace of $\ell^2(E;\R)$, and $\D_0 \subseteq \D$ is a closed subspace of $\D$.

\begin{lemma}\label{lem:gaboriau-simple}
If $G$ is finitely generated and $\bet(G) > 0$, then $\D_0 \neq \D$ on the simple Cayley graph $\Gamma = (G,E)$.
\end{lemma}

\begin{proof}
By Gaboriau's harmonic Dirichlet function criterion \cite[arXiv v3, Theorem~6.1 and Example~6.4, pp.~30--32]{Gaboriau2005}, $\bet(G) > 0$ implies that any Cayley graph $\widetilde{\Gamma} = (G, \widetilde{E})$ of $G$ with respect to a finite generating set admits a nonconstant complex-valued harmonic function of finite Dirichlet energy. Taking its real or imaginary part gives a nonconstant real-valued harmonic Dirichlet function $h \colon G \to \R$ on $\widetilde{\Gamma}$. By harmonicity ($\Delta_{\widetilde{\Gamma}} h = 0$, using the unnormalized Laplacian $\Delta h(v)=\sum_{w\sim v}(h(v)-h(w))$ counting multiplicities), $\langle dh, du \rangle_{\ell^2(\widetilde{E})} = \langle \Delta_{\widetilde{\Gamma}} h, u \rangle_{\ell^2(G)} = 0$ for every finitely supported $u \colon G \to \R$, while $dh \neq 0$ because $h$ is nonconstant and $\widetilde{\Gamma}$ is connected. Thus $dh \in \D(\widetilde{\Gamma}) \setminus \D_0(\widetilde{\Gamma})$.

If $\widetilde{\Gamma}$ is formed from $S$ with optional loops and uniformly bounded edge multiplicities $1 \le m(e) \le M$ over each simple edge $e \in E$ (for example, one may take $M=2$ when the two directions are counted separately), loops have zero difference and every $u \colon G \to \R$ satisfies
\[
  \|du\|_{\ell^2(E)}^2 \;\le\; \sum_{e \in E} m(e)\, |du(e)|^2 \;=\; \|du\|_{\ell^2(\widetilde{E})}^2 \;\le\; M\, \|du\|_{\ell^2(E)}^2.
\]
Hence $\D(\widetilde{\Gamma})$ and $\D(\Gamma)$ consist of the gradients of the exact same functions $G \to \R$ with equivalent $\ell^2$-norms, identifying $\D_0(\widetilde{\Gamma})$ with $\D_0(\Gamma)$. Therefore $dh|_\Gamma \in \D \setminus \D_0$, proving $\D_0 \neq \D$. Note that this argument uses reduced $\ell^2$-cohomology and requires no closedness of the coboundary range.
\end{proof}

\begin{lemma}[Single-edge-pinned potential]\label{lem:pin}
Assume $\D_0 \neq \D$ on $\Gamma = (G,E)$. Then there exist an edge $e_0 = (z_0, x_0) \in E$ and a function $f \colon G \to [0,1]$ whose gradient uniquely minimizes the norm in $\D$ subject to $df(e_0)=1$, with the following properties.
\begin{enumerate}
  \item $df \in \D \setminus \D_0$, $f(z_0) = 0$, and $f(x_0) = 1$.
  \item $f$ has no limit at infinity. For every $c\in\R$ there is an $\varepsilon>0$ for which infinitely many $v\in G$ satisfy $|f(v)-c|>\varepsilon$.
  \item For every $t \in (0,1)$, both strict level sets $\{v \in G : f(v) > t\}$ and $\{v \in G : f(v) < t\}$ are nonempty and induce connected subgraphs of $\Gamma$. In particular, for every $t \in (0,1) \setminus f(G)$, the cut $\cut\{v \in G : f(v) > t\}$ is a bond of $\Gamma$ containing $e_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $P_{\D} \colon \ell^2(E;\R) \to \D$ be orthogonal projection onto the closed subspace $\D$, and for each $e \in E$ set $r_e = P_{\D}(\delta_e)$, where $\delta_e \in \ell^2(E;\R)$ is the unit basis vector at $e$. For every $du \in \D$, one has $\langle r_e, du \rangle = \langle \delta_e, du \rangle = du(e)$. Because $\D_0 \subsetneq \D$ is closed, any nonzero element $w \in \D \ominus \D_0$ has some $e_0 \in E$ with $0 \neq w(e_0) = \langle r_{e_0}, w \rangle$, whence $r := r_{e_0} \in \D \setminus \D_0$. In particular $\|r\|_2^2 = \langle r, r \rangle = r(e_0) > 0$. Write $e_0 = (z_0, x_0)$ and set $\omega = r / \|r\|_2^2 \in \D \setminus \D_0$. Then $\omega(e_0) = 1$, and for every $du \in \D$ with $du(e_0) = 1$ we have $\langle \omega, du - \omega \rangle = (du(e_0) - \omega(e_0))/\|r\|_2^2 = 0$, so $\|du\|_2^2 = \|\omega\|_2^2 + \|du - \omega\|_2^2 \ge \|\omega\|_2^2$ with equality if and only if $du = \omega$. Choose $f \colon G \to \R$ with $df = \omega$ and $f(z_0) = 0$. Then $f(x_0) = f(z_0) + df(e_0) = 1$.

Clipping $f$ to $\tilde{f}(v) = \min(1, \max(0, f(v)))$ preserves $\tilde{f}(z_0) = 0$ and $\tilde{f}(x_0) = 1$ (so $d\tilde{f}(e_0) = 1$) while satisfying $|d\tilde{f}(e)| \le |df(e)|$ on every edge $e \in E$. By uniqueness of the minimum-norm gradient with value $1$ on $e_0$, we obtain $d\tilde{f} = df$, and hence $0 \le f(v) \le 1$ for all $v \in G$ by connectedness of $\Gamma$ and $\tilde{f}(z_0) = f(z_0)$.

Suppose toward a contradiction that $f(v) \to c \in [0,1]$ off finite subsets of $G$. For each integer $m \ge 1$, let $\tau_m(s) = \min(1/m, \max(-1/m, s))$ and set $u_m(v) = (f(v) - c) - \tau_m(f(v) - c)$. Then $u_m$ vanishes wherever $|f(v) - c| \le 1/m$, so $u_m$ has finite support on $G$ and $du_m \in \D_0$. On each edge $e \in E$, $df(e) - du_m(e) = d(\tau_m(f - c))(e)$ satisfies $|d(\tau_m(f - c))(e)| \le |df(e)|$ (as $\tau_m$ is $1$-Lipschitz) and $|d(\tau_m(f - c))(e)| \le 2/m \to 0$ as $m \to \infty$. Dominated convergence in $\ell^2(E;\R)$ yields $\|df - du_m\|_2 \to 0$, contradicting $df \notin \D_0$. Thus~(2) holds.

Finally, let $t \in (0,1)$. Clearly $x_0 \in \{f > t\}$ and $z_0 \in \{f < t\}$. If $\Gamma[\{f > t\}]$ had a connected component $W$ missing $x_0$, then $z_0 \notin W$ as well, and defining $h \colon G \to \R$ by $h = t$ on $W$ and $h = f$ on $G \setminus W$ would preserve $h(z_0) = 0$ and $h(x_0) = 1$ ($dh(e_0) = 1$), satisfy $|dh(e)| \le |df(e)|$ on every edge, and strictly decrease $|df(e)| = f(u) - f(w) > t - f(w) = |dh(e)|$ on every edge $e = \{u,w\}$ joining $u \in W$ to $w \in G \setminus W$ (where $f(w) \le t$ by maximality of $W$, and at least one such edge exists because $\Gamma$ is connected and $W, G \setminus W$ are nonempty). That would give $\|dh\|_2 < \|df\|_2$, contradicting minimality of $\|df\|_2$. Thus $\Gamma[\{f > t\}]$ is connected for every $t \in (0,1)$. Applying the same argument to $1 - f$ (whose gradient $-df$ is the unique minimum-norm gradient taking value $1$ on $e_0$ with reversed orientation) shows that $\Gamma[\{f < t\}]$ is connected for every $t \in (0,1)$. When $t \in (0,1) \setminus f(G)$, one has $G \setminus \{f > t\} = \{f < t\}$, so $\cut\{f > t\}$ is a bond containing $e_0$.
\end{proof}

Let $\Fpot = \{g \cdot f : g \in G\} \cup \{g \cdot (1 - f) : g \in G\}$, where $(g \cdot u)(w) = u(g^{-1}w)$ for $g,w \in G$. Because left multiplication by $g$ is an automorphism of $\Gamma$, each $F \in \Fpot$ takes values in $[0,1]$, attains $\{0,1\}$ at the endpoints of a distinguished edge $e_F \in E$, has connected strict superlevel sets $\{F > u\}$ for all $u \in (0,1)$, and has bond cuts $\cut\{F > t\}$ for all $t \in (0,1) \setminus F(G)$.

\begin{lemma}[Translated potential decay]\label{lem:product}
Assume $\D_0 \neq \D$ and \eqref{eq:bond} holds on $\Gamma = (G,E)$ with step $L \ge 1$, and put $k = \lfloor L/2 \rfloor$. Let $F, H \in \Fpot$, let $x \in G$ be the endpoint of $e_F$ with $F(x) = 1$, and let $y \in G$ be either endpoint of $e_H$. Then for every $g,v \in G$,
\begin{equation}\label{eq:estimate}
  (F(v) - F(g^{-1}y))_+\, |H(gv) - H(gx)|
  \;\le\;
  \sum_{b \in E} |dH(gb)| \sum_{\substack{a \in E \\ \distE(a,b) \le \lfloor L/2 \rfloor}} |dF(a)|.
\end{equation}
Moreover, the right-hand side of \eqref{eq:estimate} is independent of $v$ and converges to $0$ as $g$ leaves finite subsets of $G$.
\end{lemma}

\begin{proof}
Fix $g \in G$, let $z$ be the other endpoint of $e_H$, and apply Proposition~\ref{prop:two-potentials} on $\Gamma$ to $F$ and $\widetilde{H}(w) = H(gw)$ with vertices $x$, $v$, $\tilde{y} = g^{-1}y$, and $\tilde{z} = g^{-1}z$. Here $\{\tilde{y}, \tilde{z}\} = g^{-1} e_H \in E$, the endpoints $\{\widetilde{H}(\tilde{y}), \widetilde{H}(\tilde{z})\} = \{H(y), H(z)\} = \{0,1\}$ span $[0,1]$ and hence enclose $\widetilde{H}(x)$ and $\widetilde{H}(v)$, and $s = \min(F(x), F(v)) = F(v)$ because $F(v) \le 1 = F(x)$. Whenever $F(g^{-1}y) < F(v)$ and $H(gv) \neq H(gx)$, both $(F(g^{-1}y), F(v))$ and the open interval between $H(gv)$ and $H(gx)$ lie inside $(0,1)$. For every $u \in (0,1)$, $\Gamma[\{F > u\}]$ is connected by Lemma~\ref{lem:pin}(3), and for every $t \in (0,1) \setminus H(G)$ (hence almost every $t$), $\cut\{\widetilde{H} > t\} = g^{-1}\cut\{H > t\}$ is a bond of $\Gamma$, hence $L$-connected by \eqref{eq:bond}. Since $|d\widetilde{H}(b)| = |H(gb^+) - H(gb^-)| = |dH(gb)|$ for every $b \in E$ regardless of whether left multiplication by $g$ preserves or reverses the reference orientation of $gb$, \eqref{eq:general-product} yields \eqref{eq:estimate}.

To prove decay, write $B_k(b) = \{a \in E : \distE(a,b) \le k\}$. Since $\Gamma$ has constant finite vertex degree $d = |S|$, each edge shares an endpoint with at most $2(d-1)$ other edges, so $|B_k(b)| \le M_k := 1 + 2(d-1)\sum_{j=0}^{k-1} (2d-1)^j < \infty$ uniformly for all $b \in E$. Put $\alpha(b) = \sum_{a \in B_k(b)} |dF(a)|$ and $\beta(b) = |dH(b)|$. By Cauchy--Schwarz and symmetry of $\distE$,
\begin{align*}
  \sum_{b \in E} \alpha(b)^2
  &\;\le\; M_k \sum_{b \in E} \sum_{a \in B_k(b)} |dF(a)|^2 \\
  &\;=\; M_k \sum_{a \in E} |dF(a)|^2\, |B_k(a)| \;\le\; M_k^2\, \|dF\|_2^2 \;<\; \infty,
\end{align*}
so $\alpha, \beta \in \ell^2(E;\R)$. Because $b \mapsto gb$ is a bijection of $E$ onto $E$, the operator $(U_g \beta)(b) = \beta(gb)$ satisfies $\|U_g \beta\|_2 = \|\beta\|_2$ for all $g \in G$ (including elements of order two that invert an edge). If $\alpha_0, \beta_0$ have finite supports $A_0, B_0 \subseteq E$, then for each $b = \{u_1, u_2\} \in A_0$ and $b' = \{w_1, w_2\} \in B_0$ the equality $gb = b'$ holds only when $g \in \{w_1 u_1^{-1}, w_2 u_1^{-1}\}$, so $\langle \alpha_0, U_g \beta_0 \rangle = 0$ for all $g$ outside a finite subset of $G$ of size at most $2|A_0||B_0|$. Approximating $\alpha$ and $\beta$ in $\ell^2(E;\R)$ by finitely supported functions and applying Cauchy--Schwarz shows that the right-hand side $\langle \alpha, U_g \beta \rangle$ of \eqref{eq:estimate} tends to $0$ as $g \to \infty$ in $G$.
\end{proof}

\section{Equivariant compactification and the convergence property}\label{sec:compactification}

For the boundary construction in this section and Section~\ref{sec:orbits}, assume that $G$ is finitely generated with $\bet(G) > 0$ and that $\Gamma = (G,E)$ satisfies \eqref{eq:bond}, so Lemmas~\ref{lem:gaboriau-simple}--\ref{lem:product} apply. Let $\Ifam = \{\mathbf{1}_{\{u\}} : u \in G\}$ be the countable family of single-vertex indicator functions on $G$, and form the countable set of $[0,1]$-valued functions $\Cfam = \Fpot \cup \Ifam$. Give the countable product $\Pi = [0,1]^{\Cfam}$ the Tychonoff product topology, which is compact and metrizable, and define the evaluation map $\iota \colon G \to \Pi$ by $\iota(v)(\phi) = \phi(v)$ for $v \in G$ and $\phi \in \Cfam$. Left multiplication on $G$ permutes $\Cfam$ bijectively via $(h \cdot \phi)(w) = \phi(h^{-1}w)$, inducing an action of $G$ by homeomorphisms on $\Pi$ via $(h \cdot \xi)(\phi) = \xi(h^{-1} \cdot \phi)$ that satisfies $\iota(hv) = h \cdot \iota(v)$ for all $h,v \in G$.

Let $X = \overline{\iota(G)} \subseteq \Pi$ be the closure of $\iota(G)$ in $\Pi$. For each $u \in G$, the open subset $O_u = \{\xi \in \Pi : \xi(\mathbf{1}_{\{u\}}) > 1/2\}$ satisfies $O_u \cap \iota(G) = \{\iota(u)\}$, hence $O_u \cap X = \{\iota(u)\}$ because $\Pi$ is Hausdorff. Identifying $G$ with $\iota(G)$, we see that $G$ is an open, dense, discrete subset of $X$, and that the boundary $B = X \setminus G$ is a $G$-invariant closed subset of $X$. Thus both $X$ and $B$ are compact metrizable spaces on which $G$ acts by homeomorphisms. Every vertex indicator $\mathbf{1}_{\{u\}} \in \Ifam$ vanishes identically on $B$ (since $\{\xi \in X : \xi(\mathbf{1}_{\{u\}}) > 0\} = \{u\}$), so any two distinct points of $B$ are separated by some coordinate in $\Fpot$. By Lemma~\ref{lem:pin}(2), $f$ does not converge at infinity on the infinite group $G$, so there exist two sequences in $G$ escaping finite sets along which $f$ converges to distinct limits $c_1 \neq c_2$ in $[0,1]$. Passing to convergent subsequences in $X$ produces two points of $B$ with different $f$-coordinates, showing $|B| \ge 2$. We continue to write $\phi(\xi) = \xi(\phi)$ for the continuous extension of each coordinate $\phi \in \Cfam$ to $\xi \in X$.

For any sequence $(g_n)$ in $G$ and any fixed element $s \in G$, we have
\begin{equation}\label{eq:shift}
  g_n \longrightarrow a \in B \quad\Longrightarrow\quad g_n s \longrightarrow a \text{ in } X.
\end{equation}
Indeed, $(g_n)$ and $(g_n s)$ eventually leave every finite subset of $G$, so $\mathbf{1}_{\{u\}}(g_n s) = 0 = \mathbf{1}_{\{u\}}(a)$ eventually for each $u \in G$. For each $F \in \Fpot$, fix a finite path $1 = w_0, w_1, \dots, w_q = s$ in $\Gamma$ with edges $e_i = \{w_{i-1}, w_i\} \in E$. Then $|F(g_n s) - F(g_n)| \le \sum_{i=1}^q |dF(g_n e_i)| \to 0$ as $n \to \infty$ because $dF \in \ell^2(E;\R)$ and at most two elements of $G$ map a given edge $e_i$ to any given target edge. Thus $\phi(g_n s) \to \phi(a)$ for every $\phi \in \Cfam$, proving \eqref{eq:shift}.

\begin{lemma}[Compact-uniform collapse]\label{lem:collapse}
Let $(g_n)$ be a sequence in $G$ such that $g_n \to a \in B$ and $g_n^{-1} \to b \in B$ in $X$. Then $g_n \to a$ uniformly on every compact subset of $X \setminus \{b\}$.
\end{lemma}

\begin{proof}
Fix a metric $\rho$ generating the topology of $X$. Suppose toward a contradiction that there exist a compact subset $K_0 \subseteq X \setminus \{b\}$, a number $\delta > 0$, a subsequence (still written $(g_n)$), and points $z_n \in K_0$ with $\rho(g_n z_n, a) \ge \delta$ for all $n$. By compactness of $K_0$ and $X$, pass to a further subsequence with $z_n \to r \in K_0$ and $g_n z_n \to s \in X$. Then $r \neq b$ and $s \neq a$. For each $n$, continuity of $g_n \colon X \to X$ and density of $G$ in $X$ yield a vertex $v_n \in G$ satisfying $\rho(v_n, z_n) < 1/n$ and $\rho(g_n v_n, g_n z_n) < 1/n$, so $v_n \to r$ and $g_n v_n \to s$.

Neither $r$ nor $s$ can be a vertex in $G$. Indeed, if $r = u \in G$, isolation of $u$ in $X$ gives $v_n = u$ for large $n$, whence $g_n v_n = g_n u \to a$ by \eqref{eq:shift}, contradicting $s \neq a$. Symmetrically, if $s = w \in G$, then $g_n v_n = w$ for large $n$, so $v_n = g_n^{-1} w \to b$ by \eqref{eq:shift} applied to $g_n^{-1} \to b$, contradicting $r \neq b$. Therefore $r,s \in B$. Since all coordinates in $\Ifam$ vanish on $B$, the distinct boundary points $r \neq b$ differ on some coordinate in $\Fpot$. Replacing that coordinate $F_0$ by $1 - F_0 \in \Fpot$ if $F_0(r) < F_0(b)$, we obtain $F \in \Fpot$ with $F(r) > F(b)$. Likewise there exists $H \in \Fpot$ with $H(s) \neq H(a)$. Let $x \in G$ be the endpoint of $e_F$ with $F(x) = 1$, and let $y \in G$ be an endpoint of $e_H$. By \eqref{eq:shift}, $g_n^{-1} y \to b$ and $g_n x \to a$, so the left-hand side of \eqref{eq:estimate} at $g = g_n$, $v = v_n$ converges to
\[
  (F(r) - F(b))_+\, |H(s) - H(a)| \;=\; (F(r) - F(b))\, |H(s) - H(a)| \;>\; 0,
\]
whereas $(g_n)$ leaves finite subsets of $G$ and the right-hand side of \eqref{eq:estimate} converges to $0$ by Lemma~\ref{lem:product}, a contradiction.
\end{proof}

\begin{proposition}[Boundary connectedness for one-ended groups]\label{prop:one-end-connected}
If $G$ has one end (meaning that deleting any finite vertex set from $\Gamma$ leaves exactly one infinite connected component), then $B$ is connected.
\end{proposition}

\begin{proof}
Suppose toward a contradiction that $B = B_1 \sqcup B_2$ for nonempty disjoint closed subsets $B_1, B_2 \subseteq B$. Because the compact metrizable space $X$ is normal, there exist open neighborhoods $U_1, U_2$ of $B_1, B_2$ in $X$ with disjoint closures $\overline{U_1} \cap \overline{U_2} = \emptyset$. Set $G_1 = G \cap U_1$, $G_2 = G \cap U_2$, and $F_0 = G \setminus (U_1 \cup U_2) = X \setminus (U_1 \cup U_2)$. Note that $F_0$ is closed in $X$, hence compact, and consists of isolated vertices, so $F_0$ is finite. Meanwhile each $G_i$ ($i = 1,2$) is infinite because $U_i$ is an open neighborhood of a boundary point in $B_i$ and $G$ is dense in $X$.

Only finitely many edges of $\Gamma$ join $G_1$ to $G_2$. Indeed, if infinitely many edges $\{u_n, u_n s_n\} \in E$ ($u_n \in G_1$, $u_n s_n \in G_2$, $s_n \in S$) existed, finiteness of $S$ and compactness of $\overline{U_1}$ would give a subsequence of distinct vertices $u_{n_k} \to a \in \overline{U_1} \cap B$ with constant $s_{n_k} = s \in S$, and \eqref{eq:shift} would force $u_{n_k} s \to a$, placing $a \in \overline{U_1} \cap \overline{U_2} = \emptyset$. Let $F_1 \subseteq G$ be the finite vertex set obtained by adjoining to $F_0$ both endpoints of every edge joining $G_1$ to $G_2$. Then $G \setminus F_1 = (G_1 \setminus F_1) \sqcup (G_2 \setminus F_1)$ splits into two disjoint infinite vertex sets with no edge of $\Gamma$ between them. Because $\Gamma$ is connected and locally finite, $\Gamma[G \setminus F_1]$ has only finitely many connected components in total, so $G_1 \setminus F_1$ and $G_2 \setminus F_1$ each contain at least one infinite connected component of $\Gamma[G \setminus F_1]$, contradicting one-endedness of $\Gamma$.
\end{proof}

\section{Excluding finite boundary orbits and completing the proofs}\label{sec:orbits}

We now show directly on the full compactification $X = G \sqcup B$---where the isolated identity vertex $1 \in G$ remains available even if $|B| = 2$---that any finite $G$-orbit on $B$ forces $G$ to be virtually cyclic, and rule out virtual cyclicity by a linear-growth cutoff argument. Observe that every infinite sequence of pairwise distinct elements of $G$ escapes finite subsets of $G$ and therefore admits, by compactness of $X$ and isolation of $G$, a subsequence $(g_n)$ with $g_n \to a \in B$ and $g_n^{-1} \to b \in B$ as in Lemma~\ref{lem:collapse}.

\begin{lemma}[Finite orbits force virtual cyclicity]\label{lem:finite-orbit}
If $G$ has a finite orbit on $B$, then $G$ is virtually cyclic.
\end{lemma}

\begin{proof}
Let $c \in B$ have finite $G$-orbit, so $J = \Stab_G(c) = \{g \in G : gc = c\}$ has finite index $[G : J] < \infty$ in $G$. Fix a finite set $R_L \subseteq G$ of right-coset representatives so $G = \bigcup_{s \in R_L} J s$. Every point $q \in B$ is the limit of a sequence in $J$. Indeed, choosing $g_n \in G$ with $g_n \to q$, writing $g_n = j_n s_n$ ($j_n \in J$, $s_n \in R_L$), passing to a subsequence with constant $s_n = s$, and applying \eqref{eq:shift} to $s^{-1}$ yields $j_n = g_n s^{-1} \to q$.

Since $|B| \ge 2$, choose $p \in B \setminus \{c\}$ and a sequence $(j_n)$ in $J$ with $j_n \to p$. Passing to a subsequence, $j_n^{-1} \to b \in B$. We must have $b = c$, for otherwise $\{c\} \subseteq X \setminus \{b\}$ and Lemma~\ref{lem:collapse} would give $c = j_n c \to p \neq c$. Because $p,c \in B$ and $1 \in G$ are three pairwise distinct points of $X$, we may choose disjoint closed neighborhoods $A$ of $p$ and $C$ of $c$ in $X$ such that $1 \notin A \cup C$. Applying Lemma~\ref{lem:collapse} to $j_n$ on the compact set $X \setminus \Int C \subseteq X \setminus \{c\}$ and to $j_n^{-1}$ on $X \setminus \Int A \subseteq X \setminus \{p\}$ yields an element $h = j_n \in J$ satisfying simultaneously
\begin{equation}\label{eq:north-south}
  h(X \setminus \Int C) \;\subseteq\; \Int A,
  \qquad
  h^{-1}(X \setminus \Int A) \;\subseteq\; \Int C.
\end{equation}
Since $A \cap C = \emptyset$ and $1 \notin A \cup C$, \eqref{eq:north-south} gives $h(A) \subseteq \Int A \subseteq A$, $h^{-1}(C) \subseteq \Int C \subseteq C$, $h^m = h^m \cdot 1 \in \Int A \subseteq A$ for all integers $m \ge 1$, and $h^{-m} \in \Int C \subseteq C$ for all $m \ge 1$. In particular $h^m \neq 1$ for all $m \ge 1$, so $h$ has infinite order.

Take any subsequence $(m_k)$ ($m_k \to +\infty$) with $h^{m_k} \to d$ and $h^{-m_k} \to e$ in $X$. Because the powers of $h$ are distinct isolated vertices lying in $A$ for $m_k > 0$ and in $C$ for $-m_k < 0$, we have $d \in A \cap B$ and $e \in C \cap B$, whence $d \neq c$. Since $h^{m_k} c = c \neq d$, Lemma~\ref{lem:collapse} forces $e = c$. Furthermore, continuity of left multiplication by $h$ gives $h^{m_k + 1} = h \cdot h^{m_k} \to hd$, while \eqref{eq:shift} gives $h^{m_k + 1} = h^{m_k} \cdot h \to d$, so $hd = d$. Because $d \in A$ and $h(A) \subseteq \Int A$, it follows that $d = hd \in \Int A$. If $(n_k)$ ($n_k \to +\infty$) is any other subsequence with $h^{n_k} \to d' \in A \cap B$ and $h^{-n_k} \to e' \in C \cap B$, the same check gives $e' = c$, and then Lemma~\ref{lem:collapse} applied to $\{d\} \subseteq X \setminus \{c\}$ gives $d = h^{n_k} d \to d'$, so $d' = d$. By compactness of $X$, the full sequences satisfy $h^m \to d$ and $h^{-m} \to c$ as $m \to +\infty$, and by Lemma~\ref{lem:collapse} this convergence is uniform on compact subsets of $X \setminus \{c\}$ and $X \setminus \{d\}$, respectively.

Consider now the closed, hence compact, subset of $X$ defined by
\begin{equation}\label{eq:fund-set}
  K \;=\; h^{-1}(A) \setminus \Int A.
\end{equation}
We have $d \notin K$ because $d \in \Int A$, and $c \notin K$ because $c \in h^{-1}(A)$ would give $c = hc \in A \cap C = \emptyset$. Thus $K \subseteq X \setminus \{c,d\}$. Moreover, $K$ meets every $\langle h \rangle$-orbit in $X \setminus \{c,d\}$. To see this, note that for any $x \in X \setminus \{c,d\}$, one has $h^m x \to d \in \Int A$ as $m \to +\infty$ and $h^m x \to c \in \Int C \subseteq X \setminus A$ as $m \to -\infty$, while $\{m \in \Z : h^m x \in A\}$ is upward closed in $\Z$ because $h(A) \subseteq A$. Letting $\mu(x) \in \Z$ be the least integer with $h^{\mu(x)} x \in A$, the element $h^{\mu(x)-1} x$ lies outside $A$ (hence outside $\Int A$) while $h(h^{\mu(x)-1} x) \in A$, placing $h^{\mu(x)-1} x \in K$.

Fix an arbitrary element $t \in J$. Since $tc = c$ and $d \neq c$, injectivity of the homeomorphism $t$ gives $td \neq c$. For each integer $n \ge 1$, apply the first-entry exponent to the vertex $x_n = t h^{-n} \in G \subseteq X \setminus \{c,d\}$, setting $m_n = \mu(x_n) - 1 \in \Z$ so that
\[
  k_n \;:=\; h^{m_n} t h^{-n} \;\in\; K.
\]
To show that $m_n \to +\infty$ as $n \to +\infty$, fix an integer $M \in \Z$. Since $h^{-n} \to c$, continuity gives $h^{M+1} x_n = h^{M+1} t h^{-n} \to h^{M+1} tc = c \in \Int C \subseteq X \setminus A$, so $h^{M+1} x_n \notin A$ for all sufficiently large $n$, which by upward closure of $\{r \in \Z : h^r x_n \in A\}$ implies $\mu(x_n) > M + 1$ and hence $m_n > M$. Now each $k_n \in J$ satisfies $k_n c = c$, and because $h^{-n} d = d$ (as $hd = d$), we have $k_n d = h^{m_n}(td) \to d$ as $n \to +\infty$ since $td \in X \setminus \{c\}$ and $m_n \to +\infty$.

If the set $\{k_n : n \ge 1\} \subseteq G$ were infinite, we could extract a subsequence $(k_{n_i})$ of distinct elements with $k_{n_i} \to a' \in B$ and $k_{n_i}^{-1} \to b' \in B$. Since $k_{n_i} \in K$ and $K$ is closed, $a' \in K$. Yet $c \neq d$, so at least one of $c,d$ differs from $b'$. If $c \neq b'$, Lemma~\ref{lem:collapse} gives $c = k_{n_i} c \to a'$, contradicting $c \notin K$. If $d \neq b'$, Lemma~\ref{lem:collapse} gives $k_{n_i} d \to a'$, whereas $k_{n_i} d \to d$, forcing $a' = d$ and contradicting $d \notin K$. Consequently $\{k_n : n \ge 1\}$ is finite, so some subsequence $(k_{n_i})$ is constant, say $k_{n_i} = k_* \in G$. Then $k_* d = \lim_{i \to \infty} k_{n_i} d = d$, and choosing $i = 1$ gives $d = k_{n_1} d = h^{m_{n_1}} t h^{-n_1} d = h^{m_{n_1}}(td)$, whence $td = h^{-m_{n_1}} d = d$.

Thus $J$ fixes both $c$ and $d$. For any point $q \in B$, choosing a sequence $(t_n)$ in $J$ with $t_n \to q$ and passing to a subsequence with $t_n^{-1} \to b'' \in B$, at least one of $c,d$ avoids $b''$, so Lemma~\ref{lem:collapse} forces $q \in \{c,d\}$. Therefore $B = \{c,d\}$, which implies $K \subseteq X \setminus \{c,d\} = G$. Because $K$ is compact and every point of $G$ is isolated in $X$, $K$ is a \emph{finite} subset of $G$. Since every vertex $g \in G$ has some translate $h^{\mu(g)-1} g \in K$, we conclude that $G = \bigcup_{k \in K} \langle h \rangle k$, so $[G : \langle h \rangle] \le |K| < \infty$ and $G$ is virtually cyclic.
\end{proof}

\begin{lemma}\label{lem:virtually-cyclic-d0}
For any virtually cyclic group $G$, independently of the positivity assumption, $\D=\D_0$ on the simple Cayley graph of every finite symmetric generating set.
\end{lemma}

\begin{proof}
If $G$ is finite, every function $G \to \R$ has finite support and $\D = \D_0$ trivially. Assume $G$ is infinite and virtually cyclic, choose an infinite cyclic subgroup $\langle h \rangle \le G$ of finite index, and fix a finite set $R_0 \subseteq G$ of right-coset representatives so $G = \bigsqcup_{w \in R_0} \langle h \rangle w$. For each pair $(w,s) \in R_0 \times S$, write $ws = h^{a(w,s)} w'(w,s)$ with $a(w,s) \in \Z$ and $w'(w,s) \in R_0$, and set $M_0 = \max_{(w,s) \in R_0 \times S} |a(w,s)|$. Multiplying $v = h^k w$ on the right by $s \in S$ gives $vs = h^{k + a(w,s)} w'(w,s)$, changing the exponent $k$ by at most $M_0$. Writing $1 = h^{k_0} w_0$ ($w_0 \in R_0$), induction on word length $\dist_\Gamma(1,v)$ shows that the ball $B_\Gamma(1,n) = \{v \in G : \dist_\Gamma(1,v) \le n\}$ has cardinality at most $|R_0|(2(|k_0| + M_0 n) + 1) = O(n)$.

Now let $df \in \D$. For each integer $m \ge 1$, the clipped function $f_m(v) = \min(m, \max(-m, f(v)))$ is bounded and satisfies $|df_m(e)| \le |df(e)|$ with $df_m(e) \to df(e)$ pointwise as $m \to \infty$, so $\|df_m - df\|_2 \to 0$ by dominated convergence. Because $\D_0$ is closed, it therefore suffices to show $df \in \D_0$ when $\|f\|_\infty < \infty$. For each integer $n \ge 1$, the cutoff $\eta_n(v) = (1 - \dist_\Gamma(1,v)/n)_+$ is supported in the finite ball $B_\Gamma(1,n-1)$, so $\eta_n f$ has finite support and $d(\eta_n f) \in \D_0$. Every edge $e = (e^-, e^+) \in E$ satisfies $|d\eta_n(e)| \le 1/n$, with $d\eta_n(e) = 0$ unless both endpoints lie in $B_\Gamma(1,n)$. Hence $\|d\eta_n\|_2^2 \le |S|\,|B_\Gamma(1,n)|/n^2 = O(1/n) \to 0$. On each edge $e = (e^-, e^+) \in E$,
\[
  d(\eta_n f)(e) - df(e) \;=\; (\eta_n(e^+) - 1)\,df(e) + f(e^-)\,d\eta_n(e).
\]
The second term has $\ell^2$-norm at most $\|f\|_\infty \|d\eta_n\|_2 \to 0$, while $|(\eta_n(e^+) - 1)\,df(e)| \le |df(e)| \in \ell^2(E;\R)$ tends to $0$ pointwise as $n \to \infty$, hence in $\ell^2(E;\R)$ by dominated convergence. Thus $df = \lim_{n \to \infty} d(\eta_n f) \in \D_0$, proving $\D = \D_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph-main}]
By Lemma~\ref{lem:gaboriau-simple}, $\bet(G) > 0$ implies $\D_0 \neq \D$ on $\Gamma$, so $G$ is infinite and, by Lemma~\ref{lem:virtually-cyclic-d0}, $G$ is not virtually cyclic. Construct the compact metrizable space $X = G \sqcup B$ as in Section~\ref{sec:compactification}. By Lemma~\ref{lem:finite-orbit}, $G$ admits no finite orbit on $B$. Since $B$ is nonempty ($|B| \ge 2$), every $G$-orbit on $B$ is infinite, so $B$ itself is infinite and $G$ preserves no nonempty subset of $B$ of cardinality at most two. To verify minimality, let $b_0, a \in B$, choose a sequence of distinct elements $(g_n)$ in $G$ with $g_n \to a$ in $X$, and pass to a subsequence with $g_n^{-1} \to b \in B$. Because the orbit $G \cdot b_0$ is infinite, there exists $z \in (G \cdot b_0) \setminus \{b\}$, and Lemma~\ref{lem:collapse} yields $g_n z \to a$, whence $a \in \overline{G \cdot b_0}$. Every infinite sequence of distinct elements of $G$ admits a subsequence $(g_{n_k})$ with $g_{n_k} \to a \in B$ and $g_{n_k}^{-1} \to b \in B$, and restricting Lemma~\ref{lem:collapse} from $X \setminus \{b\}$ to $B \setminus \{b\}$ establishes the discrete convergence property of Definition~\ref{def:conv-fp2}(2). Thus $G$ acts minimally by homeomorphisms on the infinite compact metrizable space $B$ as a nonelementary discrete convergence group. When $G$ has one end, $B$ is connected by Proposition~\ref{prop:one-end-connected}. Finally, Sun's theorem \cite[Corollary~1.3, p.~1713, and \S4, pp.~1725--1726]{Sun2019} implies directly that $G$ is acylindrically hyperbolic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:osin33}]
The homological assumption implies finite generation by Lemma~\ref{lem:fp2-bonds}. The same lemma gives \eqref{eq:bond} for every finite symmetric generating set omitting the identity. Positivity of the first $L^2$-Betti number lets us apply Theorem~\ref{thm:graph-main}, giving all three conclusions. For the corollary take $R=\Z$ and use the cellular resolution described in Section~\ref{sec:intro}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:consequences}]
If the first $L^2$-Betti number is positive, Theorem~\ref{thm:main} gives acylindrical hyperbolicity.

By Osin \cite[Theorems~1.2 and 8.1]{Osin2016}, an acylindrically hyperbolic group has a nondegenerate hyperbolically embedded subgroup and is SQ-universal. A countable SQ-universal group has uncountably many normal subgroups because each quotient contains only countably many finitely generated subgroups, whereas there are uncountably many isomorphism types of finitely generated groups \cite[Theorem~2.33 and ensuing discussion]{DahmaniGuirardelOsin2017}. Thus no infinite simple group of type $\FP(R)$ can have $\bet>0$.

Here $G$ is finitely generated. By \cite[Theorem~2.24(c)]{DahmaniGuirardelOsin2017} there is a hyperbolically embedded subgroup isomorphic to $F_2\times K$ for a finite group $K$. Sisto \cite[Theorem~2]{Sisto2016} makes it strongly quasi-convex. Its $F_2$ factor lies at finite Hausdorff distance from the product and inherits the same property by enlarging the neighborhood bound. The preprint \cite[v2, Theorem~1.4(a)]{OsinToyosawaYang2026} gives $\mathrm{PP}(2)$.

For part~(2) the dimension conclusion of \cite[Theorem~8.3]{Osin2016} covers $1\le p<\infty$ (see also \cite[v2, Corollary~1.4(b)]{Osin2015}). Since \cite[Theorem~A]{Hamenstadt2008} takes $1<p<\infty$, we detail the endpoint $p=1$.

Write $P=F(a,b)\times K$ for the hyperbolically embedded subgroup above. For each $j\ge1$ use the Brooks counting construction \cite{Brooks1981} in the vector form of \cite[\S2, Proposition~2.1]{BBF2016}. For $w_j=ab^ja$ and $u\in F(a,b)$, count every occurrence of $w_j$ along the tree path from $1$ to $u$ by adding a unit mass at its initial vertex. Subtract the corresponding masses for the reverse path. This defines a map to $\ell^1(F(a,b))$. Its cocycle defect is bounded by $6|w_j|$ since in the tripod for $1,u,uv$ contributions on individual legs cancel, leaving only occurrences crossing the branch point. Pull back along $P\to F(a,b)$ and spread each mass uniformly over its $K$-fiber, an equivariant isometric embedding of coefficient spaces. By \cite[Corollary~1.5]{HullOsin2013}, with $\ell^1(P)\subseteq\ell^1(G)$, the resulting quasi-cocycle extends up to bounded error on $P$ to a quasi-cocycle $q_j$ on $G$.

The bounded $2$-cocycles $d q_j$ represent linearly independent classes in $H_b^2(G,\ell^1(G))$. Indeed, if a finite linear combination represents zero, the corresponding sum of $q_j$ differs from a cocycle by a bounded map. Summing coordinates is a bounded invariant functional on $\ell^1(G)$, so the corresponding linear combination of signed counts on $F(a,b)$ differs from a homomorphism by a bounded function. Powers of $a$ and of $b$ have zero counts, forcing the homomorphism to vanish. On $(ab^i)^n$ for $i,n\ge1$ the count is $n-1$ for $j=i$ and zero otherwise. Hence each coefficient vanishes.

By \cite[arXiv version, Lemma~2.8]{Thom2009} a group in $\mathcal D_{\rm reg}$ has positive first $L^2$-Betti number or already belongs to $\mathcal C_{\rm reg}$. In the former case our finiteness hypothesis and part~(2) at $p=2$ give membership as well. For part~(3) countability and the trivial finite radical give simplicity and uniqueness of the normalized trace by \cite[Theorem~2.35]{DahmaniGuirardelOsin2017}. Hull and Osin \cite[Corollary~5.10]{HullOsin2016} give the mixed identity conclusion.
\end{proof}

The next argument proves the free-subgroup conclusion directly from the dynamics, independently of Sun's theorem. Compare \cite[Theorem~4.3(1)]{Sun2019} for the general convergence-group result.

\begin{proposition}[Direct ping-pong free subgroup]\label{prop:ping-pong}
Under the hypotheses of Theorem~\ref{thm:graph-main}, $G$ contains a free subgroup of rank two.
\end{proposition}

\begin{proof}
Because $B$ is infinite with no finite $G$-orbit, pick two distinct points $a_1 \neq a_2$ in $B$ and sequences $(g_{1,n}), (g_{2,n})$ in $G$ with $g_{i,n} \to a_i$ and $g_{i,n}^{-1} \to b_i \in B$ ($i = 1,2$). Since $G \cdot b_1$ and $G \cdot b_2$ are infinite, choose $s_1 \in G$ with $b'_1 := s_1 b_1 \notin \{a_1, a_2\}$, and then choose $s_2 \in G$ with $b'_2 := s_2 b_2 \notin \{a_1, a_2, b'_1\}$. By \eqref{eq:shift} and continuity of left multiplication on $X$, the right-shifted sequences $\tilde{g}_{i,n} = g_{i,n} s_i^{-1}$ satisfy $\tilde{g}_{i,n} \to a_i$ and $\tilde{g}_{i,n}^{-1} = s_i g_{i,n}^{-1} \to b'_i$, where $a_1, b'_1, a_2, b'_2 \in B$ are pairwise distinct. Pick a fifth point $z_0 \in B \setminus \{a_1, b'_1, a_2, b'_2\}$ and pairwise disjoint closed neighborhoods $U_1^+, U_1^-, U_2^+, U_2^-$ of $a_1, b'_1, a_2, b'_2$ in $B$ all missing $z_0$. By Lemma~\ref{lem:collapse}, for sufficiently large $n$ the elements $u_i = \tilde{g}_{i,n}$ ($i = 1,2$) satisfy $u_i(B \setminus \Int U_i^-) \subseteq \Int U_i^+$ and $u_i^{-1}(B \setminus \Int U_i^+) \subseteq \Int U_i^-$. By Klein's ping-pong lemma, every nonempty reduced word in $u_1, u_2$ carries $z_0$ into one of the four interiors and thus moves $z_0$, so $\langle u_1, u_2 \rangle \le G$ is free of rank two.
\end{proof}

\section{Finite checks and scope}\label{sec:checks}

The following finite tests illustrate the hypotheses. All inputs are specified here. These checks are independent of the proofs. In particular, on a finite graph $\D_0=\D$, so no finite test verifies the infinite-group use of Lemma~\ref{lem:pin}.

\subsection*{Cuts}
Enumerate all edge subsets of the complete graph on the labelled set $\{1,\ldots,n\}$ for $2\le n\le5$. Keep connected graphs and compute the line-graph distance matrix. For each nonempty proper $T$, start from one edge of $\cut T$, repeatedly add a nearest remaining cut edge to the current set, and take $L$ to be the maximum of $1$ and all the distances used. Minimality follows because each addition crosses a partition at minimum distance, and the selected steps connect the cut. Test all $U$ satisfying the other hypotheses of Lemma~\ref{lem:cut-pair}. Count $T$ and its complement separately. The $771$ graphs give $226{,}416$ ordered pairs. Of these, $97{,}244$ have both sides of $\cut T$ connected, with $2{,}664$ attaining a positive bound exactly. Allowing disconnected $U$ yields $2{,}184$ violations. The examples in Proposition~\ref{prop:sharp-radius} were also checked for $0\le r\le31$ on paths and $2\le L\le65$ on cycles.

\subsection*{Pinned functions}
On $P_5,C_6,C_8$, the cube, $K_{3,3}$ and the Petersen graph use steps $1,3,4,2,2,3$, respectively. The last step is sufficient even though $2$ also works. The cube and $K_{3,3}$ are Cayley graphs on three involutions, the latter using the three transpositions in the symmetric group on three letters. Enumerate bonds to check each step. For each ordered pair of oriented edges, prescribe $1,0$ in that order at the ends of the first edge for $F$, and likewise on the second for $H$. Solve the remaining averaging equations by rational elimination. Use $x$ at the $1$-end of the first edge, both orders $y,z$ of the second edge and every vertex $v$ in \eqref{eq:general-product}. The $2|V|(2|E|)^2$ cases per graph total $37{,}568$, with $9{,}360$ positive left sides and no violations.

These computations do not imply optimality for the restricted family in Lemma~\ref{lem:product}. Its decay argument uses a pairing of square-summable functions. Two $\ell^p$ bounds with $p>2$ alone do not give this estimate. The separate proper proximality question in \cite[v2, Problem~5.2]{OsinToyosawaYang2026} and the higher-dimensional vanishing arguments in \cite{OpenAI2026,Alderliefste2026} are outside the scope of this paper.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}